\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}

\title[Unimodal genus distributions]{Unimodal genus distributions for products of cubic outerplanar graphs and for planar graphs of bounded degree}
\author{Vamshi Jandhyala}
\date{26 December 2026. Preprint v1; not peer reviewed}

\begin{document}

\begin{abstract}
Mohar conjectured that the genus distribution of every graph is unimodal, and Gross asked whether this holds for cubic outerplanar graphs. Chen and Yang reduced Gross's question to the matching number of a random edge subset of a tree, and showed that log-concavity fails there. We prove unimodality in three regimes. First, a coefficient test whose finite products are always unimodal shows that every finite product of the tree polynomials of diameter at most four is unimodal; this covers all products of the Chen--Yang examples, and in such products log-concavity can fail only where consecutive coefficients grow by a factor at least $13$. Second, for an arbitrary forest the product is unimodal when the expected matching deficit $D$ is at most $1/2$ or at least an absolute constant $D_0$; consequently all but an exponentially small proportion of $2$-connected cubic outerplanar multigraphs have unimodal genus distributions. Third, for simple planar graphs of bounded degree that are $2$-vertex-connected and $3$-edge-connected, the genus distribution has no secondary peak more than $O(\sqrt n)$ from its mean, and it is unimodal for all large $n$ when $o(\sqrt n)$ edges cut the graph into pieces of size $o(n)$, in particular for bounded treewidth.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A rotation system of a connected graph $G$ assigns to each vertex a cyclic order of its incident edge-ends, and determines a cellular embedding of $G$ in an orientable surface. Write $g_k(G)$ for the number of rotation systems whose surface has genus $k$, and $\Gamma_G(x)=\sum_kg_k(G)x^k$ for the genus polynomial. Duke's interpolation theorem \cite{duke} says the support of $(g_k)$ is an interval. Gross, Robbins and Tucker \cite{grt} conjectured that $(g_k)$ is always log-concave; Mohar \cite{mohar} disproved this and conjectured the weaker property.

\begin{quote}
\emph{Conjecture (Mohar \cite[Conjecture~10]{mohar}).} For every connected graph $G$ the genus distribution $(g_k(G))_k$ is unimodal.
\end{quote}

Gross \cite[Research Problem~1]{gross} asked the question for a class that has resisted it: ``Determine whether the genus distribution of every cubic outerplanar graph is unimodal.'' Chen and Wang \cite{chenwang} verified log-concavity for $2$-connected cubic outerplanar graphs below $33$ vertices. Chen and Yang \cite{chenyang} gave the reduction we start from. A $2$-connected cubic outerplane multigraph $G_T$ is built from a plane tree $T$, its characteristic tree, and \cite[Proposition~1]{chenyang}
\begin{equation}\label{eq:cy}
\Gamma_{G_T}(x)=2^{e(T)}Z_T(x),\qquad Z_T(x)=\sum_{F\subseteq E(T)}x^{\mu(F)},
\end{equation}
where $\mu(F)$ is the matching number of the spanning subgraph $(V(T),F)$. So the genus distribution is the law of the matching number of a uniformly random edge subset of $T$. Chen and Yang found trees $T_{s,r}$ for which $Z_T$ is not log-concave \cite[Section~3]{chenyang}, and they restate Mohar's conjecture as open \cite[Conjecture~3]{chenyang}. Unimodality is not preserved by products, $(1,1,10)^2=(1,2,21,20,100)$, and the bridge factorisation below turns every connected subcubic outerplanar graph into a product of such polynomials. A proof for single trees would therefore not settle Gross's question for graphs with bridges.

\subsection*{Results}
For a forest $H$ write $Z_H=\prod_TZ_T$ over its components. Keep each edge of $H$ independently with probability $\frac12$, obtaining $F$, and put
\[
J=\mu(H)-\mu(F),\qquad D=\E J,\qquad b_j=\Pr(J=j).
\]
Then $b_j=2^{-|E(H)|}[x^{\mu(H)-j}]Z_H$: the sequence $(b_j)$ is $Z_H$ reversed and normalised. We call $J$ the \emph{deficit} and $D$ the \emph{expected deficit}; by \eqref{eq:cy}, $D$ is the maximum genus minus the mean genus of $G_T$ under a uniformly random rotation system.

\begin{theorem}\label{thm:trees}
Let $T_1,\dots,T_r$ be trees, each of which satisfies one of the following:
\begin{enumerate}
\item[(a)] $T_i$ has diameter at most four;
\item[(b)] $T_i$ consists of an edge $\ell\rho$ and at most $100$ further vertices adjacent to $\ell$ or $\rho$, each of them the centre of a star with any number of leaves (possibly none);
\item[(c)] $T_i$ is obtained from a tree $K$ by attaching $d_v\ge1$ new leaves at each vertex $v$ of $K$, and with $w_v=1/(2^{d_v}-1)$,
\[
\sum_{v\in V(K)}w_v+\frac12\sum_{uv\in E(K)}w_uw_v\le1;
\]
\item[(d)] the reversed coefficient sequence of $Z_{T_i}$ passes the test of Definition~\ref{def:test} for some $h\ge0$, or $Z_{T_i}$ is log-concave.
\end{enumerate}
Then $\prod_iZ_{T_i}$ is unimodal. If every $T_i$ satisfies (a) and $c_0,\dots,c_N$ are the coefficients of the product, then
\[
c_i^2<c_{i-1}c_{i+1}\quad\Longrightarrow\quad\frac{c_{i+1}}{c_i}>\frac{c_i}{c_{i-1}}\ge13 .
\]
\end{theorem}

The Chen--Yang trees $T_{s,r}$ have diameter at most four, so every finite product of them, with any parameters, is unimodal, and log-concavity can fail there only on a stretch where the coefficients grow by a factor at least $13$ at each step. Class (b) uses an exact finite certificate; class (c) contains trees of unbounded diameter.

\begin{theorem}\label{thm:forest}
Let $H$ be a finite forest with expected deficit $D$.
\begin{enumerate}
\item[(a)] If $D\le\frac12$, or if $U\le1$ for some rooting of the components (the quantity $U$ of Section~\ref{sec:small}, which depends on the rooting), then $Z_H$ is unimodal. The second condition reaches beyond the first: three disjoint paths on three vertices, rooted at their centres, have $D=\frac34$ and $U=1$.
\item[(b)] There is an absolute constant $D_0<\infty$ such that if $D\ge D_0$ then $Z_H$ rises strictly and then falls strictly, with at most two equal adjacent maxima. For every fixed $K$, if $D$ is large enough then $b_j^2>b_{j-1}b_{j+1}$ for every $0<j<\mu(H)$ with $|j-D|\le KD/\log D$. Uniformly over forests, $\Var J$ is of order $D$ as $D\to\infty$.
\end{enumerate}
There are no restrictions on degrees, diameter or the number of components.
\end{theorem}

We do not evaluate $D_0$, and Theorem~\ref{thm:forest} does not cover forests with $\frac12<D<D_0$ and $U>1$ for every rooting; some of these are covered by Theorem~\ref{thm:trees}, and in general the range remains open. It contains forests of unbounded size, since a star with many leaves contributes almost nothing to $D$. The proof of (b) also locates any possible valley within bounded distance of the top of the support (Remark~\ref{rem:valley}).

\begin{corollary}\label{cor:degree}
For each $\Delta$ there is $n_0(\Delta)$ such that $Z_T$ is unimodal for every tree $T$ of maximum degree at most $\Delta$ with at least $n_0(\Delta)$ vertices. The number of $n$-vertex trees $T$, even counted as rooted ordered trees, for which $Z_T$ is not unimodal is at most $\exp(O(n\log\log n/\log n))$. Consequently the proportion of $2$-connected cubic outerplanar multigraphs on $N$ vertices whose genus distribution is not unimodal is $\exp(-\Omega(N))$, whether the graphs are counted labelled or unlabelled.
\end{corollary}

Theorems~\ref{thm:trees} and~\ref{thm:forest} transfer to connected subcubic outerplanar graphs through the bridge factorisation (Proposition~\ref{prop:outer}): such a graph has a unimodal genus distribution whenever the characteristic trees of its bridgeless components, taken together, meet the hypothesis of either theorem.

The third result leaves the outerplanar world. Its hypotheses exclude outerplanar graphs, which have $2$-edge cuts.

\begin{theorem}\label{thm:planar}
Fix $\Delta$. Let $G$ range over simple planar graphs of maximum degree at most $\Delta$ that are $2$-vertex-connected and $3$-edge-connected, let $n=|V(G)|$, let $X$ be the genus of a uniformly random rotation system, $m=\E X$ and $M=\max X$.
\begin{enumerate}
\item[(a)] $\Var X=\Theta(n)$, and there is $C=C(\Delta)$ such that for large $n$ and every $0\le i<M$: if $i<m-C\sqrt n$ then $g_i<g_{i+1}$, and if $i>m+C\sqrt n$ then $g_i>g_{i+1}$.
\item[(b)] Along any sequence in this class in which $o(\sqrt n)$ edges can be deleted to leave components of $o(n)$ vertices, the genus distribution is eventually unimodal, rising strictly and then falling strictly with at most two equal adjacent maxima, and for every fixed $K$ it is strictly log-concave on $|i-m|\le K\sqrt n$ for large $n$.
\item[(c)] In particular there is $n_1(\Delta,w)$ such that every $3$-connected planar graph of maximum degree at most $\Delta$ and treewidth at most $w$ with at least $n_1$ vertices has a unimodal genus distribution; the same holds along sequences with treewidth $o(\sqrt n)$.
\item[(d)] Part (b) still holds for connected simple graphs of bounded degree, satisfying its cut condition, that differ in $o(n)$ edges from graphs of the class, with the strict rise and fall understood on the support $\{i:g_i>0\}$; such graphs can have unbounded minimum genus.
\end{enumerate}
\end{theorem}

\subsection*{Related work and methods}
The bridge factorisation is the bar-amalgamation formula of Gross and Furst \cite{grossfurst}. A unimodal sequence convolved with a log-concave one is unimodal (Ibragimov \cite{ibragimov}; Keilson and Gerber \cite{keilson}), and ultra-log-concave sequences are closed under convolution (Liggett \cite{liggett}); neither applies here, since the Chen--Yang factors are not log-concave. McDonald's Bernoulli-part decomposition \cite{mcdonald} gives local limit theorems for sums of integer-valued variables, and for powers of one polynomial Odlyzko and Richmond \cite[Theorem~1]{odlyzkorichmond} show that $P^k$ is unimodal for all large $k$ when $P$ has degree $d$, nonnegative coefficients, and positive coefficients of $1,x,x^{d-1},x^d$; what is new here is uniformity over all forests and heterogeneous products with no large power. The test of Definition~\ref{def:test} contains ultra-log-concavity as the case $h=0$ with nonincreasing $u_j$, and allows $u_j$ to increase by up to $1$ per step. Chen, Fang, Gao and Zhang \cite{cfgz} prove asymptotic normality of embedding distributions for several families of graphs; asymptotic normality alone does not exclude a small second peak in the tails, which is the main difficulty in Theorems~\ref{thm:forest}(b) and~\ref{thm:planar}. Zhang, Peng and Chen \cite{zpc} prove central limit theorems for linear families, Chen and Yang \cite{cywheels} show that the genus polynomials of wheels are real-rooted, and Gao \cite{gao} studies the genus distribution of rooted cubic maps, aggregated over all cubic graphs. Kahn's normal law \cite{kahn} concerns the size of a uniformly random matching, and the zero-location criteria of Lebowitz, Pittel, Ruelle and Speer \cite{lprs} need control of the zeros of the generating function, which we do not have. To our knowledge none of these gives unimodality in the settings above.

The proofs of Theorems~\ref{thm:forest}(b) and~\ref{thm:planar} share a scheme. Exponential tilting moves a given cut $i$ to the median of the tilted law. Far from the centre, explicit injections compare adjacent coefficients directly. At moderate tilts, a decomposition into pieces with few shared vertices or cut edges shows that the tilted law is a mixture of translated fair binomials with linearly many trials, which pins the ratio $b_{i+1}/b_i$ to within $1+o(\text{tilt})$ of the tilt factor. At small tilts, a central limit theorem combined with Fourier inversion of second differences gives strict log-concavity.

\section{From graphs to forests}\label{sec:reduction}

\begin{lemma}[Bridge factorisation \cite{grossfurst}]\label{lem:bridge}
If $e$ is a bridge of a connected graph $G$ and $G_1,G_2$ are the components of $G-e$, then $\Gamma_G=c\,\Gamma_{G_1}\Gamma_{G_2}$ for a positive integer $c$.
\end{lemma}

\begin{proof}
Deleting $e$ restricts each rotation system of $G$ to one of $G_1$ and one of $G_2$, and every pair of restricted systems has the same number $c$ of extensions: each end of $e$ is inserted in any gap of the cyclic order at its endpoint (one choice at an isolated vertex). The facial walk through $e$ traverses it twice, once in each direction, and consists of a closed walk on each side joined by the two traversals; deleting $e$ splits it into two faces (the empty face if a side is a single vertex) and leaves every other face unchanged. Euler's formula then gives $\mathrm{genus}(G)=\mathrm{genus}(G_1)+\mathrm{genus}(G_2)$ for corresponding systems.
\end{proof}

\begin{proposition}\label{prop:outer}
Let $G$ be a connected subcubic outerplanar multigraph. Then $\Gamma_G$ is a positive constant times $\prod_TZ_T$, the product over the characteristic trees $T$ of those bridgeless components of $G$ that are not a single vertex, a cycle, or a vertex with a loop.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:bridge}, $\Gamma_G$ is a positive constant times the product over the bridgeless components. Single vertices, cycles and lone loops have one rotation class up to a constant factor and contribute constants. Every other bridgeless component $B$ has minimum degree at least two. A loop in $B$ with a further incident edge would make that edge a bridge, so $B$ has no loops. A cut vertex of $B$ would need at least two incident edges in each piece it separates, impossible at degree at most three; so $B$ is $2$-connected. In an outerplane drawing of $B$ the outer face is then bounded by a cycle through every vertex (a repeated vertex on the boundary would separate the sectors there and be a cut vertex), and the other edges are noncrossing chords; since degrees are at most three, chords have disjoint ends. Suppressing the vertices of degree two on the outer cycle changes neither rotations nor face counts, since each forced traversal becomes a single edge. If $B$ has a chord, the result is a cubic outerplane multigraph whose chords form a perfect matching (this includes the triple edge on two vertices). Its bounded faces alternate between outer edges and chords, and adjacency across chords forms a tree, since each chord splits a region in two; this is the characteristic-tree construction of \cite[Section~2.1]{chenyang}, and \eqref{eq:cy} applies.
\end{proof}

So for every result about products $\prod Z_T$ below there is a corresponding statement for connected subcubic outerplanar graphs, with the forest of characteristic trees in place of $H$.

\section{A coefficient test for unimodal products}\label{sec:product}

\begin{definition}\label{def:test}
Let $f=\sum_{j=0}^da_jx^j$ have all $a_j>0$, and put $a_{d+1}=0$. We say $f$ \emph{passes the test with parameter $h\ge0$} if
\begin{equation}\label{eq:test}
u_j=(j+1+h)\frac{a_{j+1}}{a_j}\quad\text{satisfies}\quad u_{j+1}-u_j\le1\qquad(0\le j<d),
\end{equation}
that is, $u_j-j$ is nonincreasing on $0\le j\le d$.
\end{definition}

For each $j$ the condition is linear in $h$, so the admissible $h$ form an interval. With $h=0$ and $u_j$ nonincreasing it is ultra-log-concavity, which is closed under products by Liggett's theorem \cite{liggett}; \eqref{eq:test} allows $u_j$ to increase by up to one at each step, at the price of a correction $h$ that the proof below absorbs. For a sequence $C_k$ positive exactly on $s\le k\le s+d$ with $s$ a nonnegative integer, testing $a_j=C_{s+j}$ with $h=s$ amounts, after clearing denominators, to
\begin{equation}\label{eq:testcleared}
kC_k^2+C_{k-1}C_k-(k+1)C_{k-1}C_{k+1}\ge0
\end{equation}
at the indices $s<k<s+d$; the last comparison of \eqref{eq:test} is automatic because $u_d=0$. The test itself is not closed under multiplication: $(9,3,2)$ and $(1,10)$ pass with $h=0$, but their product $(9,93,32,20)$ fails for every $h\ge0$, since $u_2-u_1=(3+h)\tfrac{20}{32}-(2+h)\tfrac{32}{93}>1$. Lemma~\ref{lem:product} only asserts that the product is unimodal.

\begin{lemma}[Product lemma]\label{lem:product}
If $f_1,\dots,f_r$ each pass the test, with parameters $h_1,\dots,h_r$, then $P=\prod_if_i$ is unimodal. More precisely, writing $\Delta P_k=P_k-P_{k-1}$ (with $P_{-1}=0$), there is no $1\le k\le\deg P$ with $\Delta P_k\le0<\Delta P_{k+1}$.
\end{lemma}

\begin{proof}
Constant factors change neither the hypothesis nor the conclusion, so we discard them and assume every $f_i$ has positive degree. We prove the precise form by induction on $\deg P$; degree zero is immediate. Write $a_{ij}=[x^j]f_i$ and $R_i=P/f_i$. Each $R_i$ is a product of polynomials passing the test, of smaller degree, so by induction its first differences are nonnegative and then nonpositive, and moreover a positive difference $\Delta(R_i)_l>0$ forces $\Delta(R_i)_{l'}>0$ for all $0\le l'\le l$ (the support of $R_i$ starts at $0$).

\emph{A tie cannot be followed by a rise.} Suppose $\Delta P_k=0$ with $1\le k\le\deg P$, and fix $i$. The numbers $b_{ij}=a_{ij}\Delta(R_i)_{k-j}$, $0\le j\le\deg f_i$, sum to $\Delta(f_iR_i)_k=\Delta P_k=0$. As $j$ increases the index $k-j$ decreases, so the $b_{ij}$ are nonpositive and then nonnegative. Since $u_{ij}-j$ is nonincreasing in $j$, subtracting its value at the sign change shows
\begin{equation}\label{eq:tie1}
\sum_j(u_{ij}-j)b_{ij}\le0 .
\end{equation}
Moreover $\Delta(R_i)_{k+1}\le0$: otherwise all $\Delta(R_i)_{l}$ with $0\le l\le k$ are positive, every $b_{ij}\ge0$ and $b_{i0}>0$, contradicting the zero sum. Put $H=\sum_ih_i$. Counting each monomial of $P$ of total degree $l$ with weight $\sum_i(j_i+h_i)=l+H$, and then with weight $l$,
\[
\sum_{i,j}u_{ij}b_{ij}=(k+1+H)P_{k+1}-(k+H)P_k-\sum_ih_ia_{i0}\Delta(R_i)_{k+1},\qquad
\sum_{i,j}jb_{ij}=kP_k-(k-1)P_{k-1};
\]
in the first, reindexing $j+1\to j$ omits the terms $j=0$, which is the last sum. Subtracting, using $P_k=P_{k-1}$, \eqref{eq:tie1} and $\Delta(R_i)_{k+1}\le0$,
\[
0\ \ge\ (k+1+H)\Delta P_{k+1}-\sum_ih_ia_{i0}\Delta(R_i)_{k+1}\ \ge\ (k+1+H)\Delta P_{k+1}.
\]
So $\Delta P_{k+1}\le0$.

\emph{A fall cannot be followed by a rise.} Suppose $\Delta P_k<0<\Delta P_{k+1}$ with $1\le k\le\deg P$, and choose any $i$. Since $\Delta P_k=\sum_ja_{ij}\Delta(R_i)_{k-j}<0$, some $\Delta(R_i)_{k-j}<0$, and unimodality of $R_i$ gives $\Delta(R_i)_{k+1}\le0$. Now decrease $a_{i0}$ continuously to $0$, keeping all other coefficients. $R_i$ does not change, $\Delta P_{k+1}$ changes at rate $-\Delta(R_i)_{k+1}\ge0$ and stays positive, and \eqref{eq:test} continues to hold for $f_i$ because only $u_{i0}$ increases. At the end, $P=xQ$ where $Q$ is a product of polynomials passing the test ($(f_i-a_{i0})/x$ passes with parameter $h_i+1$) of total degree $\deg P-1$, and $\Delta Q_k=\Delta P_{k+1}>0$. If $k\ge2$ the induction hypothesis for $Q$ gives $\Delta Q_{k-1}>0$, that is $\Delta P_k>0$; if $k=1$ then $\Delta P_1=P_1>0$ since $P_0=0$. So $\Delta P_k$ passes from negative to positive while $\Delta P_{k+1}$ stays positive, and at some intermediate point $\Delta P_k=0<\Delta P_{k+1}$. There all factors still pass the test and have positive constant terms, contradicting the previous paragraph.
\end{proof}

\begin{lemma}[\cite{ibragimov,keilson}]\label{lem:lc}
If $P$ is unimodal and $L$ is log-concave with no internal zeros, then $PL$ is unimodal.
\end{lemma}

\begin{proof}
Suppose $\Delta(PL)_k<0<\Delta(PL)_l$ with $k<l$. Write $\Delta(PL)=(\Delta P)*L$ and split $\Delta P$ into its positive part, with values $p_i$ at indices $i$, and its negative part, with magnitudes $n_j$ at indices $j$; unimodality of $P$ gives $i<j$ for every contributing pair. The two inequalities give $\sum_ip_iL_{k-i}<\sum_jn_jL_{k-j}$ and $\sum_ip_iL_{l-i}>\sum_jn_jL_{l-j}$; multiplying crosswise,
\[
\sum_{i,j}p_in_jL_{l-i}L_{k-j}>\sum_{i,j}p_in_jL_{k-i}L_{l-j}.
\]
For $i<j$ and $k<l$ the indices $k-i$ and $l-j$ lie between $k-j$ and $l-i$ and have the same sum, so log-concavity with no internal zeros gives $L_{l-i}L_{k-j}\le L_{k-i}L_{l-j}$ term by term, a contradiction.
\end{proof}

Since reversing a product reverses each factor, Theorem~\ref{thm:trees} follows from Lemmas~\ref{lem:product} and~\ref{lem:lc} once each of the classes (a)--(c) is shown to pass the test after reversal; this is the content of the next section. ($Z_T$ has no internal zeros: adding an edge changes the matching number by at most one.)

\section{Trees that pass the test}\label{sec:classes}

\subsection{Diameter at most four}
Root a tree of diameter at most four at the middle vertex of a longest path. Its $s$ children are centres of stars (possibly with no leaves). We prove more than needed: keep each leaf edge independently with any probability in $(0,1)$, and each root edge independently with a common absence probability $q\in(0,1)$; assume first that every star has at least one leaf.

Let $Y$ count the stars with no retained leaf edge and $e_j=\Pr(Y=j)$. Every nonempty star contributes one matching edge, and the root adds one exactly when it keeps an edge to an empty star (using it at a nonempty star only replaces that star's edge). Given $Y=j$ this fails with probability $q^j$. So the deficit $s-\mu$ has law
\begin{equation}\label{eq:d4law}
a_j=q^je_j+(1-q^{j+1})e_{j+1}\qquad(0\le j\le s),
\end{equation}
and for fair edges these are the reversed coefficients of $Z_T$ divided by $2^{e(T)}$.

The ratios $R_j=(j+1)e_{j+1}/e_j$ are nonincreasing. Indeed $\sum_je_jx^j$ is a product of linear factors with real nonpositive roots, so its $j$-th derivative $g$ is real-rooted, and $(g')^2-gg''=g^2\sum_\rho(x-\rho)^{-2}\ge0$ at $x=0$ gives $R_j\ge R_{j+1}$.

\begin{lemma}\label{lem:d4}
The sequence \eqref{eq:d4law} passes the test with $h=1$. For $q=\frac12$ one has $u_{j+1}-u_j\le\frac{8}{105}$ for all $j$.
\end{lemma}

\begin{proof}
With $h=1$, $u_j=(j+2)a_{j+1}/a_j$, and dividing \eqref{eq:d4law} by $e_{i+1}$,
\[
\frac{a_{i+1}}{a_i}=\frac{q^{i+1}+(1-q^{i+2})R_{i+1}/(i+2)}{q^i(i+1)/R_i+1-q^{i+1}},
\]
which increases in both $R_i$ and $R_{i+1}$. Fix $0\le j\le s-2$ and $t=R_{j+1}$. Since $R_j\ge t\ge R_{j+2}$, replacing $R_j$ and $R_{j+2}$ by $t$ can only increase $u_{j+1}-u_j$. With all three ratios equal to $t$, put $z=q^j$ and
\[
A,B,C=(1-q^{j+i+1})t+(j+i+1)q^{j+i}\qquad(i=0,1,2).
\]
Then $u_j=tB/A$, $u_{j+1}=tC/B$, and
\[
AC-B^2=-qzt^2(1-q)^2+zt(1-q)\bigl((j+1)(1-q)-2q\bigr)-q^2z^2 .
\]
Dropping the negative terms and using $AB\ge t^2(1-q^{j+1})(1-q^{j+2})$,
\[
u_{j+1}-u_j=\frac{t(AC-B^2)}{AB}\le\frac{q^j(j+1)(1-q)^2}{(1-q^{j+1})(1-q^{j+2})}\le1,
\]
by $(j+1)q^j\le1+q+\dots+q^j$ and $1-q\le1-q^{j+2}$. The last comparison $j=s-1$ is automatic. For $q=\frac12$ keep the term $-2q$: then $(j+1)(1-q)-2q=(j-1)/2$, so the bound is nonpositive for $j\le1$, and for $j\ge2$ it is at most $\frac{(j-1)2^{-j}/4}{(1-2^{-j-1})(1-2^{-j-2})}\le\frac{1/16}{(7/8)(15/16)}=\frac8{105}$, using $(j-1)2^{-j}\le\frac14$.
\end{proof}

A star with no leaves is a star with one leaf edge of retention probability $0$, and the endpoint cases follow by letting probabilities tend to $0$ or $1$. Unimodality is a closed condition for a fixed number of coefficients (a finite union over the position of the mode of closed sets). For use of the test in mixed products: if the limit sequence begins with $b$ zeros, remove them and use $h=1+b$; the inequalities with positive denominators pass to the limit, and the limit has no internal zeros since adding an edge changes the matching number by at most one.

\begin{proof}[Proof of Theorem~\ref{thm:trees}, class (a) and the factor $13$]
Class (a) follows from Lemma~\ref{lem:d4} and Lemma~\ref{lem:product}. Replacing $a_j$ by $\lambda^ja_j$ multiplies every $u_j$ by $\lambda$, so in the fair case the reversed sequences still pass the test for $0<\lambda\le\frac{105}8$, and $(\lambda^{-i}c_i)_i$ is unimodal for every $0<\lambda\le13$ when all factors are of diameter at most four. If $c_i^2<c_{i-1}c_{i+1}$ and $c_i/c_{i-1}<13$, choose $\lambda$ with $c_i/c_{i-1}<\lambda<\min(13,c_{i+1}/c_i)$; then $\lambda^{-i}c_i$ has a strict valley at $i$, a contradiction.
\end{proof}

\subsection{Private leaves}
Let $T$ be built from a tree $K$ with $N$ vertices by attaching $d_v\ge1$ leaves at each $v$. For a fair edge subset, let $S$ be the set of vertices of $K$ with no retained private leaf edge, and $B$ the set of retained edges of $K$. All vertices outside $S$ can be matched to their own leaves (exchanging any matching edge of $K$ at such a vertex for a leaf edge), so the deficit is
\[
J=|S|-\mu(B[S]).
\]
Conditional on $B$, the weight of $S$ is proportional to $w_S=\prod_{v\in S}w_v$ with $w_v=1/(2^{d_v}-1)$.

Fix $B$ and a maximum matching of each induced subgraph $B[S]$. Partition $S$ into its matched pairs and unmatched vertices; there are $J(S)$ parts. Deleting an unmatched vertex keeps the matching number, and deleting a matched pair lowers it by exactly one (a larger matching would extend by the pair). So deleting any part lowers $J$ by one. Let $a_j$ be the total weight of sets $S$ with $J(S)=j$, averaged over $B$. Reversing a deletion, the added part determines the original set, its extra weight is $w_v$ or $w_uw_v$, and in the latter case the edge $uv$ must be in $B$, independently of the edges inside the smaller set. Summing over all additions, even those a deletion would not have chosen,
\[
(j+1)a_{j+1}\le\Bigl(\sum_vw_v+\frac12\sum_{uv\in E(K)}w_uw_v\Bigr)a_j .
\]
Under the hypothesis of class (c), every $u_j$ with $h=0$ lies in $[0,1]$, which implies \eqref{eq:test}.

\subsection{A central edge with at most $100$ star branches}
Let the central edge be $\ell\rho$ and let $s\le100$ branches hang from $\ell$ or $\rho$, branch $i$ a star centre with $d_i$ leaves. A branch is \emph{empty} if none of its leaf edges is retained. As before every nonempty branch is matched to a leaf. For a set $S$ of empty branches with $i$ of them at $\ell$ and $j$ at $\rho$, let $r\in\{0,1,2\}$ be two minus the number of further matching edges obtained at $\ell$ and $\rho$; the deficit relative to $s+2$ is $|S|+r$. Counting choices of the $i+j$ attachment edges of empty branches and of the central edge, the numbers of choices giving $r=0,1,2$ are
\[
W(i,j)=\bigl(2(2^i-1)(2^j-1),\ 2(2^i-1+2^j-1)+1,\ 1\bigr):
\]
both centres gain if each has a usable attachment; with one usable side the gain is one; with none, the central edge decides. With one formal variable $x_i$ per branch put
\[
C_k=\sum_{S,r:\,|S|+r=k}\Bigl(\prod_{i\in S}x_i\Bigr)W_r(i,j).
\]
Substituting $x_i=1/(2(2^{d_i}-1))$ and multiplying by $\prod_i2(2^{d_i}-1)$ gives the exact counts (a nonempty branch has $2^{d_i}-1$ leaf patterns and two choices for its attachment edge); a branch with no leaves corresponds to the leading coefficient in $x_i$.

\begin{proposition}\label{prop:c100}
For $s\le100$, every monomial coefficient of the polynomial \eqref{eq:testcleared} built from these $C_k$ is nonnegative. Hence the reversed sequence passes the test, with $h$ equal to the number of initial zeros.
\end{proposition}

This is an exact finite computation (Section~\ref{sec:computations}). Each variable occurs in a product of two $C$'s zero, one or two times; writing $d,e$ for the numbers of variables occurring twice at $\ell$ and at $\rho$, $u\le v$ for the numbers occurring once, and $n=u+v$, $H=d+e$, only the quadruples with $n+H\le100$ matter. A negative term can come only from $C_{k-1}C_{k+1}$, with $m=2k-2H-n\in\{0,\dots,4\}$ of the parity of $n$. The certificate evaluates the three products in \eqref{eq:testcleared} for all $2{,}343{,}926$ groups and checks $5{,}882{,}578$ coefficients; an independent bivariate certificate agrees. It says nothing about $101$ branches.

\section{Forests: stars, a size parameter, and the tails}\label{sec:small}

Let $H$ be a forest, $m=\mu(H)$, and keep edges with probability $\frac12$. Every value $0\le j\le m$ of $J$ has positive probability (keep subsets of a fixed maximum matching).

Root each component and process vertices from the leaves up: a vertex goes to $C$ if it has a child outside $C$, and to $I$ otherwise. Then $I$ is independent and $C$ covers every edge. For $v\in C$, its \emph{star} consists of the $d_v\ge1$ edges from $v$ to its children in $I$; the stars are vertex-disjoint, and one edge from each shows $m=|C|$. Put
\[
q_v=2^{-d_v},\qquad W=\sum_{v\in C}q_v,\qquad U=\sum_{v\in C}\frac{q_v}{1-q_v}\le2W .
\]
A star is \emph{empty} if none of its edges is kept; let $Y$ count empty stars, so $J\le Y$. A centre is \emph{blocked} if its star and its parent edge (if any) are all absent, and $B$ counts blocked centres. The defining edge sets are disjoint (a parent edge of a centre has its child in $C$, a star edge has it in $I$), so blocking events are independent with probabilities $p_v\in[q_v/2,q_v]$. A blocked centre can be matched only to a child in $C$, and two blocked centres cannot be matched to each other, so $B\le J$. Hence
\begin{equation}\label{eq:WD}
W/2\le D\le W .
\end{equation}

\begin{lemma}\label{lem:tails}
For $1\le j\le m$ and $0\le i<m$,
\[
jb_j\le U(b_j+b_{j-1}),\qquad Wb_i\le2ib_i+2(i+1)b_{i+1}.
\]
Consequently $b_j<b_{j-1}$ for $j>2U$ and $b_i<b_{i+1}$ for $4i+2<W$.
\end{lemma}

\begin{proof}
For the first, at deficit $j$ mark an empty star and replace its empty pattern by a uniformly chosen nonempty one; the deficit stays or drops by one. At a given output the incoming probability through a given star is at most the output probability times $1/(2^{d_v}-1)$. Summing over stars and using $Y\ge j$ gives the bound; the same argument bounds $\E[Y_S\mathbf 1_{J=j}]\le U_S(b_j+b_{j-1})$ for any set $S$ of centres, with the sums restricted to $S$. For the second, send mass $q_v$ times each input probability to the configuration obtained by clearing the star and parent edge of $v$; the deficit stays or rises by one, an output receives at most $q_v/p_v\le2$ times its probability from each centre, and only blocked centres receive mass. Use $B\le J$ and sum.
\end{proof}

If $U\le1$ the first inequality gives $(j-1)b_j\le b_{j-1}$, so $b_j\le b_{j-1}$ for $j\ge2$: the sequence is nonincreasing from $b_1$ on, hence unimodal whatever the order of $b_0$ and $b_1$. This is the $U\le1$ case of Theorem~\ref{thm:forest}(a).

\begin{lemma}\label{lem:ratio}
Let $u_v=q_v/(1-q_v)$ and $P(x)=\prod_{v\in C}(1+u_vx)=\sum_le_lx^l$. Then for $1\le j\le m$,
\[
\frac{b_j}{b_{j-1}}\le\sum_{l\ge1}\frac{e_l}{\binom{j-1+l}{l}}.
\]
\end{lemma}

\begin{proof}
From deficit $j$, repeatedly choose a uniformly random empty star and replace it by a uniformly random nonempty pattern, until the deficit first drops to $j-1$; this happens since $J\le Y$ and each step lowers $Y$ by one and $J$ by at most one. Fix a final configuration with $y\ge j-1$ empty stars. For an ordered list of $l$ replaced stars the initial configuration is obtained by clearing them, with the same fair probability, and the probability of that path is at most $\prod u_v/((y+l)(y+l-1)\cdots(y+1))$. Summing over the $l!$ orders and all subsets, allowing invalid paths, gives the bound since $y\ge j-1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:forest}(a) for $D\le\frac12$]
By \eqref{eq:WD}, $W\le1$. For $j\ge3$ we may assume at least three centres, and $1/\binom{j-1+l}{l}\le2/((l+1)(l+2))$; at most one $q_v$ equals $\frac12$, all others are at most $\frac14$ with $u_v\le\frac43q_v$, so $U\le\frac53$, and with $e_l\le U^l/l!$ Lemma~\ref{lem:ratio} gives
\[
\frac{b_j}{b_{j-1}}\le\sum_{l\ge1}\frac{2(5/3)^l}{(l+2)!}<1 .
\]
For $j=2$ suppose $b_2>b_1$. Then $\Pr(J\ge2)>\frac12\Pr(J\ge1)$, so $D>\frac32\Pr(J\ge1)$ and $\Pr(J=0)>\frac23$. Since $J=0$ forces no centre to be blocked, $\frac23<\prod_v(1-q_v/2)$. If all $q_v\le\frac14$ then $W<2\log\frac32<\frac56$, $U<\frac{10}9$, and the bound of Lemma~\ref{lem:ratio} is at most $\sum_{l\ge1}(10/9)^l/(l+1)!<1$. Otherwise exactly one $q_v=\frac12$ (two would give $(3/4)^2<\frac23$), the others sum to less than $2\log\frac98<\frac14$, so $P(x)\le(1+x)e^{x/3}$ on $[0,1]$; since $1/\binom{1+l}{l}=\int_0^1x^l\,dx$, the bound of Lemma~\ref{lem:ratio} at $j=2$ equals $\int_0^1(P(x)-1)\,dx$, which is at most $\int_0^1((1+x)e^{x/3}-1)\,dx=5-3e^{1/3}<1$. Each series is bounded by summing through $l=4$ and bounding the tail by the $l=5$ term times $\frac43$; the logarithm bounds use $e^{5/12}>\frac32$ and $\log(1+x)<x$. So $b_j\le b_{j-1}$ for all $j\ge2$, and the sequence is unimodal.
\end{proof}

\section{Forests with large expected deficit}\label{sec:large}

Throughout this section $W\to\infty$; by \eqref{eq:WD} this is the same as $D\to\infty$. All constants are absolute unless indicated, and every statement ``for large $W$'' is uniform over forests (equivalently, it holds along every sequence of forests and indices satisfying the stated conditions).

\subsection{Tilts}
For real $t$ let $\Pr_t$ have density $e^{tJ}/\E e^{tJ}$ with respect to fair edge sampling. For each cut $0\le i<m$ let $t_i$ be the unique real with $\Pr_{t_i}(J\le i)=\frac12$; the left side decreases continuously and strictly from $1$ to $0$ as $t$ runs over $\mathbb R$, and $t_i$ increases strictly with $i$. Note $\Pr_t(J=i+1)/\Pr_t(J=i)=e^t\,b_{i+1}/b_i$.

\begin{lemma}\label{lem:bigtilt}
There is an absolute $T\ge1$ such that for large $W$: $t_i<-T$ implies $b_{i+1}>b_i$, and $t_i>T$ implies $b_{i+1}<b_i$.
\end{lemma}

\begin{proof}
\emph{Negative tilts.} $\Pr(J=0)\ge\prod_v(1-q_v)\ge e^{-2W}$, so at tilt $-T$ the probability of $J>i$ is at most $e^{2W-T(i+1)}<\frac12$ when $i\ge W/16$ and $T$ is large. So $t_i<-T$ forces $i<W/16$, and Lemma~\ref{lem:tails} gives the rise.

\emph{Positive tilts.} By Lemma~\ref{lem:tails} we may assume $i+1\le4W$. Let $S=\{v\in C:d_v\ge20\}$, $s=|C\setminus S|$ and $W_S=\sum_{v\in S}q_v$.

If $W_S\ge W/1000$, the blocking probabilities in $S$ sum to at least $W/2000$, each at most $2^{-20}$. Greedily form $\lceil12W\rceil$ disjoint groups, closing each when its sum first reaches $10^{-5}$; for large $W$ there is room since each group costs at most $10^{-5}+2^{-20}$. Each group contains a blocked centre with probability at least $1-e^{-10^{-5}}$, independently, so $\Pr(J\ge12W)\ge e^{-cW}$ by $B\le J$, and $\Pr_T(J\le4W)\le e^{cW-8TW}<\frac12$ for large $T$. So $t_i\le T$.

If $W_S<W/1000$ then $1.998W\le s\le2^{19}W$. Clearing every edge not incident with $S$ (at most $20s$ star edges and at most $s$ edges among the centres outside $S$, which induce a forest) forces $J\ge s$, so $\Pr_T(J\le i)<\frac12$ for $i\le s-W/20$ once $T$ is large. It remains to show the fall at $j=i+1>s-W/20$. Suppose $b_j\ge b_{j-1}$. The restricted form of Lemma~\ref{lem:tails} gives $\E[Y_S\mid J=j]\le2U_S\le4W_S<W/250$, so at least $0.92$ of the mass at $j$ has $Y_S\le W/20$. Fix one edge in each star outside $S$. On this good event at most $m-j-(|S|-Y_S)=s-j+Y_S\le W/10$ of these $s$ fixed edges are present, since together with one edge of each nonempty star of $S$ they form a matching. Inserting any one missing fixed edge keeps $Y_S$ and changes the deficit to $j$ or $j-1$, and each output has at most $W/10+1$ preimages by the same bound. So $0.92(s-W/10)b_j\le(W/10+1)(b_j+b_{j-1})$, impossible for large $W$.
\end{proof}

\subsection{A separator decomposition}
We split the forest into edge \emph{pieces}; a piece contains the endpoints of its edges, and vertices keep their labels $C$ or $I$ and their original stars. The weight of a piece is the sum over its $C$-vertices of $2^{-d}$, where $d$ counts the star edges of that vertex inside the piece (a centre with $d=0$ contributes $1$). For a piece $P$ put $R_P=\mu(F\cap P)$ and $J_P=|C\cap V(P)|-R_P$. Still $0\le J_P\le Y_P$, the number of empty stars in $P$ (counting deterministic ones), and
\begin{equation}\label{eq:mgf}
\E e^{uY_P}\le\exp\bigl(w(e^u-1)\bigr)\qquad(u\ge0).
\end{equation}

\begin{lemma}\label{lem:split}
A piece of weight $w\ge100$ can be split into two pieces meeting in at most one vertex, with weights $w_1,w_2$ satisfying $w/5\le w_i\le4w/5$ and $w\le w_1+w_2\le w+2$.
\end{lemma}

\begin{proof}
Give vertices their current weights (zero on $I$). If a component weighs more than $w/2$, walk inside it towards a branch heavier than half the component until none exists; the endpoint is a weighted centroid. Take as units each branch at the centroid together with its edge to the centroid, and each other component. Excluding the centroid the units weigh at most $w/2$ each and at least $w-1$ in total. Accumulate units until the total reaches $w/4$ (it is then at most $3w/4$) and put the rest on the other side. Only the shared centroid changes weight, replaced by two weights each at most $1$ and at least its old weight.
\end{proof}

Splitting recursively all pieces of weight above $L$ (with $100\le L<W$) gives terminal pieces of weights in $[L/5,L]$, whose number $N$ satisfies $W/L\le N$ and $N(L/5-2)\le W$; the depth is $O(\log W)$. At each split the child ranks sum to the parent rank or one more, since at most one shared vertex must be freed in a matching; so $0\le\sum_PR_P-\mu(F)\le N-1$ over the terminal pieces. A terminal piece has a boundary vertex wherever it meets another, and the boundary counts sum to at most $2(N-1)$.

\begin{lemma}\label{lem:moments}
Fix $a>0$. For $|t|\le a/\log W$ give each piece $P$ the law proportional to $e^{-tR_P}$ times the fair law, with standard deviation $v_P$ and fourth central moment $f_P$ of $R_P$. Then uniformly for large $W$, for every piece produced by the splitting,
\[
v_P^2\le C_a(w+1),\qquad f_P\le C'_a(w+1)^2 .
\]
\end{lemma}

\begin{proof}
Continue splitting down to threshold $100$. Terminal pieces have both moments bounded by \eqref{eq:mgf}, since for $|t|\le1$ the density is proportional to $e^{tJ_P}$ with normaliser at least $e^{-100}$. At a split, the parent law relative to the product of the child laws has density in $[e^{-|t|},e^{|t|}]$, because the rank error lies in $[0,1]$. Hence under the parent law the child sum has standard deviation at most $e^{|t|/2}(v_1^2+v_2^2)^{1/2}$ (bound its mean-square deviation from the product-law mean), and the rank error has standard deviation at most $1$, giving
\[
v_P^2\le(1+w^{-1/4})e^{|t|}(v_1^2+v_2^2)+1+w^{1/4}.
\]
Along each descending path the product of the multipliers is $O_a(1)$ (the depth is $O(\log W)$, $|t|\le a/\log W$, and the $w^{-1/4}$ form a geometric series by Lemma~\ref{lem:split}). The additive terms $1+w^{1/4}$ summed over the internal nodes below a piece of weight $w_0$ are $O(w_0)$: nodes with weights in $[100(5/4)^h,100(5/4)^{h+1})$ are incomparable, so their weights sum to $O(w_0)$, and their contribution is $O(w_0(4/5)^{3h/4})$. This proves the variance bound. For the fourth moment, let $Z$ be the child sum centred at its product-law mean; its product-law fourth moment is $f_1+f_2+6v_1^2v_2^2$, and its parent-law mean is at most $(e^{|t|}-1)(v_1^2+v_2^2)^{1/2}$ in absolute value. Minkowski's inequality in $L^4$ gives
\[
f_P^{1/4}\le e^{|t|/4}(f_1+f_2+6v_1^2v_2^2)^{1/4}+(e^{|t|}-1)(v_1^2+v_2^2)^{1/2}+1 .
\]
Induct on $f_P\le Mw^2$ for $w\ge20$ (every child of a split has $w\ge20$). At an internal node $w_1^2+w_2^2\le\frac45w(w+2)\le0.816w^2$; dividing by $\sqrt w$ and using the variance bound, the right side is at most $e^{|t|/4}(0.816M+O_a(1))^{1/4}+O_a(1)$, which is at most $M^{1/4}$ for a large constant $M$ since $e^{|t|}\le1.05$.
\end{proof}

\subsection{Fair bits inside the tilted law}

\begin{lemma}\label{lem:bits}
For each fixed $T$, if $|t|\le T$ and $W$ is large, the law of $J$ under $\Pr_t$ is a mixture of integer translates of $\Bin(n,\frac12)$ with $0\le n\le CW$ and $\Pr(n<cW)\le e^{-cW}$, the constants depending on $T$. In particular $\Var_tJ\ge c'W$. The same holds inside a piece of weight $w$, tilted by its own deficit, provided at most $w/1000$ of its centres have no star edge in the piece (internal or boundary).
\end{lemma}

\begin{proof}
Split at $L=200$. At least half of the terminal pieces have at most four boundary vertices; fix one, with boundary $B_0$. Call \emph{special} the vertices of $B_0$ and the parent (in the piece) of any boundary vertex in $I$; there are at most eight. Nonspecial centres have their whole stars in the piece (a vertex missing an incident edge is a boundary vertex) and none of their star children is special. Force absent the edge from each special vertex to its parent, when present in the piece; these at most eight edges avoid the stars of nonspecial centres. Consider the disjoint events, both including these absences: (1) every nonspecial centre has a nonempty star; (2) exactly one nonspecial centre has an empty star, and its parent edge (if in the piece) is absent too. The $q_v$ of nonspecial centres sum to between $32$ and $200$, so (1) has fair probability at least $e^{-400}$, and the ratio of (2) to (1) is about $\sum q_v/(1-q_v)$ up to a factor two; both are bounded below by an absolute constant.

On either event match each successful nonspecial centre to a star child, and remove these centres. The failed centre, if any, is then isolated: it has no edge to its parent or to an $I$-child, and its $C$-children are successful or cut off. The remaining edges of the piece join special vertices to nonspecial $I$-children (special-to-special edges are cut), and they avoid the chosen star edges. So for \emph{every} exterior configuration the matching number is the number of successful nonspecial centres plus the matching number of the exterior together with these residual edges, and passing from event (1) to event (2) raises the global deficit by exactly one. The residual edges have the same fair law on both events. Exposing which pieces are in the union of the two events, the residual edges and everything outside, leaves an independent binary choice in each such piece, and this works simultaneously for pieces sharing a boundary vertex because the removed star edges avoid boundary vertices.

Under the tilt these choices stay independent with odds multiplied by $e^t$, so both outcomes keep probability bounded below. Given any exterior, the union has tilted probability bounded below: the global rank differs from exterior rank plus piece rank by at most four, so the conditional density is $e^{t(J_P+h)}$ with $0\le h\le4$ after removing a constant, its fair expectation is bounded by \eqref{eq:mgf}, and $J_P\le9$ on the union. Exposing the union indicators one at a time and coupling with independent uniforms shows that at least $cW$ pieces are usable except with probability $e^{-cW}$. A Bernoulli variable whose two values both have probability at least $\eta$ is a mixture of a fair bit, with weight $2\eta$, and another law; applying this to the choices and a binomial bound again proves the mixture statement, and the variance bound follows by conditional variance. For a piece with inherited labels, discard the terminal pieces containing a nonspecial centre with $d=0$ (a centre shared by several pieces is already special, and each nonspecial centre lies in only one terminal piece); under the proviso at least $w/400-w/1000$ usable pieces remain. The proviso cannot be restricted to internal centres: the inner spokes of a subdivided star rooted at its hub form a piece of unbounded weight whose centres all lie on the boundary with $d=0$, and whose matching number is at most one.
\end{proof}

\subsection{A median cut is not in a deep gap}

\begin{lemma}\label{lem:median}
Let $t=t_i$ with $|t|\le T$ and $p(k)=\Pr_t(J=k)$. Then $|\log(p(i+1)/p(i))|=O(\sqrt{\log W/W})$.
\end{lemma}

\begin{proof}
First, for constants $A_1,A_2$ there is $k$ with $|k-i|\le A_1\log W$ and $p(k)\ge W^{-A_2}$. Split with $L=200$ and order the terminal pieces from left to right in the splitting tree. At each prefix at most $O(\log W)$ vertices meet edges on both sides (each such vertex is shared at a split spanning the cut, and these splits form one chain), and a single piece meets the rest in at most the depth many vertices. For each terminal piece $J_P=O(\log W)$ except with $\Pr_t$-probability $W^{-3}$: given the exterior the density is $e^{t(J_P+h)}$ with $0\le h=O(\log W)$, its normaliser is at least $e^{-T(\E J_P+O(\log W))}$ by Jensen with $\E J_P\le200$, and the conditional moment of $e^{J_P}$ is polynomial in $W$ by \eqref{eq:mgf} at $T+1$; apply Markov. Take two independent tilted configurations; with probability $\frac14-o(1)$ the first has $J\le i$, the second $J>i$, and all terminal deficits obey the bound. Exchange a growing prefix of pieces between them. Each step changes the first deficit by $O(\log W)$, so at some prefix it is within $O(\log W)$ of $i$. A fixed prefix exchange is a bijection on pairs that changes the sum of the two deficits by at most twice the boundary count, so it changes the joint probability by a factor $W^{O(1)}$. Summing over $O(W)$ prefixes and $O(\log W)$ indices proves the claim.

Now use Lemma~\ref{lem:bits}. Discard the mixture components with $n<cW$, and those whose binomial centre is more than $A_3\sqrt{W\log W}$ from $i$; at each of $k,i,i+1$ the discarded mass is $O(W^{-M})$ with $M>A_2+5$, by Lemma~\ref{lem:bits} and the bound $2e^{-2x^2/n}$ for a fair binomial at distance $x$. For each remaining component every one-step ratio between these indices is $(n-r)/(r+1)=1+O(\sqrt{\log W/W})$, so over $O(\log W)$ steps the ratio of masses is $1+o(1)$. Hence the retained masses at $i$ and $i+1$ are at least $W^{-A_2}/2$, and the one-step estimate survives summation and restoring the discarded mass.
\end{proof}

Since $\sqrt{\log W/W}=o(1/\log W)$, Lemmas~\ref{lem:bigtilt} and~\ref{lem:median} give: for each fixed $a>0$ and large $W$,
\begin{equation}\label{eq:signs}
t_i<-a/\log W\Rightarrow b_{i+1}>b_i,\qquad t_i>a/\log W\Rightarrow b_{i+1}<b_i .
\end{equation}

\subsection{Curvature at small tilts}

\begin{lemma}\label{lem:curv}
Fix $a>0$. For large $W$, if $|t_i|\le a/\log W$ and $0<i<m$ then $b_i^2>b_{i-1}b_{i+1}$.
\end{lemma}

\begin{proof}
Write $t=t_i$. Split with $L=W/\sqrt{\log W}$, so $N=O(\sqrt{\log W})$, and put $X=m-\sum_PR_P$, so that $0\le J-X\le N-1$. Let $Q$ be the law proportional to $e^{tX}$ times the fair law; under $Q$ the pieces are independent, each tilted by its own deficit, and the density of $\Pr_t$ relative to $Q$ lies in $[e^{-|t|N},e^{|t|N}]$, which tends to $1$. Let $z=\E_QX$ and $\sigma^2=\Var_QX$. All pieces have weight at least $L/5$ and at most $O(\log W)$ centres that lost all their star edges (by the boundary bound), so Lemma~\ref{lem:bits} within pieces gives $\sigma^2\ge cW$, and Lemma~\ref{lem:moments} gives $\sigma^2=O_a(W)$ and a Lyapunov ratio $O_a(NL^{3/2}/W^{3/2})=O_a(\sqrt{L/W})=o(1)$. So $(X-z)/\sigma$ is asymptotically standard normal under $Q$, and, by the density comparison and $N/\sigma=o(1)$, so is $(J-z)/\sigma$ under $\Pr_t$; since $i$ is a median, $(i-z)/\sigma\to0$.

By Lemma~\ref{lem:bits}, $|\E_te^{\mathrm i\theta J}|\le e^{-cW\theta^2}+e^{-cW}$ for $|\theta|\le\pi$, since a fair bit has characteristic function of modulus $|\cos(\theta/2)|\le e^{-\theta^2/8}$. Fourier inversion gives
\[
\sigma^3\bigl(p(i-1)-2p(i)+p(i+1)\bigr)=\frac1{2\pi}\int_{-\pi\sigma}^{\pi\sigma}\E_te^{\mathrm iu(J-z)/\sigma}e^{-\mathrm iu(i-z)/\sigma}\,\sigma^2(2\cos(u/\sigma)-2)\,du .
\]
The last factor tends to $-u^2$ and is at most $u^2$ in modulus, the integrand is dominated by $u^2e^{-c_au^2}$ plus a part of total integral $O(\sigma^3e^{-cW})$, and the characteristic functions converge. So the left side tends to $-\frac1{2\pi}\int u^2e^{-u^2/2}du=-1/\sqrt{2\pi}<0$. For large $W$, $p(i)$ exceeds the average of its neighbours, hence their geometric mean, and the inequality $p(i)^2>p(i-1)p(i+1)$ is invariant under geometric tilting, giving $b_i^2>b_{i-1}b_{i+1}$. Uniformity follows because a violating sequence would contradict the same limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:forest}(b)]
In increasing order of the cuts $i=0,\dots,m-1$, the ratios $b_{i+1}/b_i$ are first above $1$ by \eqref{eq:signs}, then strictly decreasing while $|t_i|\le a/\log W$ by Lemma~\ref{lem:curv}, then below $1$; each stretch may be empty. A strictly decreasing run of ratios crosses $1$ at most once with a possible equality, so the sequence rises strictly, has at most two equal adjacent maxima, and falls strictly. Lemmas~\ref{lem:moments} and~\ref{lem:bits} at $t=0$ with \eqref{eq:WD} give $\Var J\asymp D$.

For the window, let $G(t)=\log\E e^{tJ}$; then $G(0)=0$, $G'(0)=D$ and $G''(t)=\Var_tJ\ge cW$ for $|t|\le1$ by Lemma~\ref{lem:bits}, so $G(t)\ge tD+cWt^2/2$ there. At $t=a/\log W$, $\Pr_t(J\le i)\le\exp(t(i-D)-cWt^2/2)$, and at $t=-a/\log W$ the same bound holds for $\Pr_t(J>i)$. For fixed $K$, \eqref{eq:WD} gives $KD/\log D\le2KW/\log W$ for large $W$, and with $a>4K/c$ both bounds tend to $0$ when $|i-D|\le KD/\log D$. Hence $|t_i|\le a/\log W$ there, and Lemma~\ref{lem:curv} applies.
\end{proof}

\begin{remark}\label{rem:valley}
By Lemma~\ref{lem:tails}, in any forest a strict fall followed later by a strict rise can occur only at cuts $i<l$ with $4i+2\ge W$ and $l+1<2U$. So a counterexample, if one exists, has its valley within an absolute distance $2U\le4W$ of deficit zero, that is near the maximum genus, however large the forest.
\end{remark}

\begin{proof}[Proof of Corollary~\ref{cor:degree}]
Since $\sum_{v\in C}d_v\le|E(H)|$, convexity gives $W\ge m2^{-|E(H)|/m}$ for $m>0$. If $T$ has maximum degree $\Delta$, then $|E(T)|\le m\Delta$ (the $m$ vertices of $C$ cover all edges), so $W\ge m2^{-\Delta}\ge(n-1)2^{-\Delta}/\Delta\to\infty$ and Theorem~\ref{thm:forest}(b) applies.

For the count, if $m\ge2n/\log_2n$ then $W\ge m2^{-n/m}\ge m/\sqrt n\to\infty$, so exceptions eventually have $m<2n/\log_2n$. At most $m-1$ vertices of $I$ have degree at least two (the degrees in $I$ sum to at most $n-1$ and $|I|=n-m$), so in any rooting at most $2m$ vertices have children. A rooted ordered tree is determined by its preorder sequence of child counts, and sequences with $h$ positive entries number at most $\binom nh\binom{n-2}{h-1}$; summing over $h\le4n/\log_2n$ with $\binom nk\le(en/k)^k$ gives $\exp(O(n\log\log n/\log n))$. Forgetting the root and orders bounds plane and abstract trees too.

By \cite[Section~2.1]{chenyang} each plane tree of order $n$ gives one $2$-connected cubic outerplanar multigraph on $N=2(n-1)$ vertices up to isomorphism, and all arise so; hence at most $\exp(o(N))$ unlabelled graphs are exceptions. Distinct abstract trees give distinct graphs: in an outerplane drawing a chord with nonconsecutive ends lies on no Hamiltonian cycle (deleting its ends separates the two open arcs of the outer cycle), so the Hamiltonian cyclic order is unique up to rotation and reversal, the chord pattern is determined (parallel edges on consecutive vertices only choose which copy is outer), and the pattern determines the abstract tree of regions. The trees obtained from a path on $k=\lfloor n/3\rfloor$ vertices by attaching one leaf at each path vertex, $n-3k$ extra leaves at the first, and two extra leaves at one vertex of each successive pair (chosen independently), with one more leaf at the leftover vertex if $k$ is odd, give at least $2^{\lfloor k/2\rfloor-1}$ non-isomorphic trees, since deleting all leaves recovers the path and only path reversal can identify two choices; so there are $\exp(\Omega(N))$ graphs. Finally an automorphism preserves the Hamiltonian cyclic order up to reversal, so the automorphism group has order at most $2N$, and each unlabelled graph gives between $N!/(2N)$ and $N!$ labelled ones. Either way the exceptional proportion is $\exp(-\Omega(N))$.
\end{proof}

\section{Planar graphs of bounded degree}\label{sec:planar}

In this section $G$ is a simple planar graph of maximum degree at most $\Delta$, $2$-vertex-connected and $3$-edge-connected, $n=|V(G)|\to\infty$, and constants depend on $\Delta$. Fix a plane reference rotation. Its faces are simple cycles (by $2$-connectivity), and two distinct faces share at most one edge: arcs through the two faces joining the midpoints of two shared edges would form a closed curve meeting $G$ in just those two edges, a $2$-edge cut. So a face of length $l$ has $l$ distinct neighbours across its edges. Put $\beta=|E|-n+1$; there are $\beta+1\ge n/2+2$ faces.

\subsection{Corner changes and cuts}
A \emph{corner} is a consecutive pair in a cyclic order at a vertex. A \emph{three-corner change} cuts a cyclic order at three corners and exchanges two of the three blocks. It permutes the three successors by a $3$-cycle, so the number of faces changes by $0$ or $\pm2$; if the three corners lie on three distinct faces, they merge and the genus rises by one. These changes connect all rotations, so the support is an interval. For a disconnected graph take the sum of the component genera. Inserting an edge into chosen gaps either joins components without changing this sum or changes it by $0$ or $+1$, so for any partition of $V$ into parts $P$ with $b$ edges between parts,
\begin{equation}\label{eq:cut}
0\le X-\sum_PX_P\le b,\qquad0\le M-\sum_PM_P\le b,
\end{equation}
where $X_P,M_P$ refer to the induced subgraphs with restricted rotations; the $X_P$ are independent under the uniform measure. Write $b_P$ for the number of edges leaving $P$. By the planar separator theorem \cite{liptontarjan}, applied recursively with separator vertices as singletons, there are partitions into parts of size at most $L$ with
\begin{equation}\label{eq:sep}
b=O(n/\sqrt L).
\end{equation}

\begin{lemma}\label{lem:pairs}
If $b=o(n)$ and a union of parts contains at least $\eta n$ vertices, then it contains $\Omega_\eta(n)$ vertex-disjoint pairs of short reference faces meeting at a vertex, each pair inside one part. On such a union $\sum M_P=\Omega(n)$; in particular $M=\Omega(n)$.
\end{lemma}

\begin{proof}
Tracing the restricted rotation of a part $P$, it has at least $|E(P)|-|P|+1$ facial walks, of which at most $b_P$ use a gap with a deleted edge; so at least $|P|/2-O(b_P)$ reference faces lie wholly in $P$. Face lengths sum to at most $\Delta n$, so discarding faces longer than a large constant leaves at least $0.4$ times the union size in short faces, each of length at least three; counting incidences with the degree bound gives linearly many vertices on two of them, and greedy selection loses only a bounded factor. Each pair contains a figure eight (two cycles meeting at one vertex) or a theta graph, and from a genus-zero rotation a single three-corner change of the ambient graph gives that subgraph genus one (reverse the order of the three paths at one end of a theta; interleave the two pairs of ends of a figure eight); these changes at disjoint pairs persist, and \eqref{eq:cut} gives the bound on $\sum M_P$.
\end{proof}

\subsection{The lower tail}
\begin{lemma}\label{lem:lowtail}
If $k=o(n)$ then $g_{k+1}/g_k\to\infty$.
\end{lemma}

\begin{proof}
Suppose the ratio is bounded along a subsequence. Fix $L$ and a partition \eqref{eq:sep}. Say a part \emph{allows a change} if changing rotations inside it alone can reach genus $k+1$ with its restricted genus positive. Count pairs (input of genus $k$, allowing part), mapping each to one output: an output has at most $k+1$ possible parts by \eqref{eq:cut}, and at most $((\Delta-1)!)^L$ preimages per part. Hence some input has $o(n)$ allowing parts for each fixed $L$, and letting $L\to\infty$ slowly along a further subsequence their total size is $o(n)$ and $b=o(n)$. Also discard the at most $k$ parts of positive restricted genus. In the remaining parts Lemma~\ref{lem:pairs} gives disjoint face pairs, so some part has more than $b_P$ of them. Making their switches one at a time from the input raises its restricted genus above $b_P$, which by \eqref{eq:cut} for the part and its complement raises the global genus; at the first time it reaches $k+1$ the part already has positive restricted genus, so it allows a change, a contradiction.
\end{proof}

\subsection{A binary form and a sparse choice of rotations}
Over $\mathbb F_2$ let $V$ be the cycle space of $G$, of dimension $\beta$. For a rotation, list the edges at each vertex in rotation order from any starting point and define
\[
B(x,y)=\sum_ex_ey_e+\sum_v\sum_{i<j}x_{e_i(v)}y_{e_j(v)} .
\]
Changing the starting point makes no difference by evenness, and $B$ is alternating (at a vertex of $x$-degree $2d$ the local self-pairing is $\binom{2d}2\equiv d$, which cancels the edge term). Its radical is spanned by the facial boundaries: assign bits to the corners at each vertex, changing by $x_e$ when passing the dart of $e$; the mismatch vector along edges has dot product $B(x,y)$ with $y$, and $x$ is in the radical exactly when the mismatch is a cut, that is when corner bits can be chosen constant on facial walks. Since the only nonzero facial labelling with zero jumps is the all-ones labelling, any proper subset of facial boundaries is independent, and Euler's formula gives the rank formula; it is the cycle-space form of Mohar's overlap-matrix theorem \cite{mohar89}, and the sparse choice of $B$ is what we need below:
\[
\operatorname{rank}B=2X .
\]
For the plane reference $B=0$, and changing the rotation at $v$ adds a local alternating form $D_v$, the sum of $x_ey_f+x_fy_e$ over pairs inverted relative to the reference.

\begin{lemma}[Sparse choice]\label{lem:sparse}
Fix all rotations outside a part $P$. If genus at least $k$ is attainable by changing rotations in $P$, it is attainable at cost at most $M_P+b_P$, where a vertex with $r$ changed reference corners costs $\lfloor r/2\rfloor$.
\end{lemma}

\begin{proof}
For an alternating form $D$ let $D^{[j]}$ be the alternating $2j$-form summing products of pairings over all pair partitions of its arguments ($D^{[0]}=1$); then $(D+E)^{[k]}=\sum_jD^{[j]}\wedge E^{[k-j]}$, and a form of rank $2h$ has $D^{[j]}\ne0$ exactly for $j\le h$. At a vertex of degree $d$, take as coordinates the partial sums of the dart bits at the gaps after the first through penultimate dart. For each $2j$-subset of these coordinates, cutting there and at the end gap, keeping the first block and reversing the order of the other $2j$ blocks costs at most $j$, and its difference form uses only the selected coordinates. In the sums $X_1,\dots,X_{2j}$ of the reversed blocks it is $\sum_{a\ne b}X_aY_b$, with zero diagonal and all off-diagonal entries one; with $i_1<\dots<i_{2j}$ the selected gaps and $s_a$ the partial sum at gap $i_a$, $X_a=s_a+s_{a+1}$ for $a<2j$ and $X_{2j}=s_{2j}$ (the total dart sum is even), and in these coordinates the matrix becomes the adjacency matrix of a path on $2j$ vertices. Its determinant $d_{2j}$ satisfies $d_{2j}=-d_{2j-2}$ and $d_2=-1$, so it is nonsingular over $\mathbb F_2$; hence its $j$-th divided power is the volume form on those coordinates and higher powers vanish. Correcting lower degrees successively, every truncated tuple $(D_v^{[l]})_{l\le j}$ (entries above $j$ set to zero) lies in the span of full tuples of local orders of cost at most $j$. Now $D_P=\sum_{v\in P}D_v$ has rank at most $2(M_P+b_P)$ by \eqref{eq:cut} with plane exterior, so in the expansion of $(E+D_P)^{[k]}$, $E$ the exterior form, all terms of patch degree above $M_P+b_P$ vanish, and some term with local degrees $j_v$, $\sum j_v\le M_P+b_P$, is nonzero. Isolating it with the differences of truncations at $j_v$ and $j_v-1$ and using multilinearity gives an actual choice of local orders with nonzero $k$-th divided power and cost at most $\sum j_v$.
\end{proof}

\subsection{The upper tail}
Call a part \emph{marked} if it contains two whole reference faces meeting at a vertex with all their reference corners preserved. At the meeting vertex the two corners and any third one lie on three distinct actual faces, and the three-corner change raises the genus; doing this in every marked part,
\begin{equation}\label{eq:marked}
\#\{\text{marked parts}\}\le M-X .
\end{equation}

\begin{lemma}\label{lem:uptail}
If $M-k=o(n)$ then $g_{k-1}/g_k\to\infty$.
\end{lemma}

\begin{proof}
Suppose the ratio is bounded along a subsequence, and pass to a further subsequence with either $d:=\beta-2M=o(n)$ or $d=\Omega(n)$; in the first case require of a marked part only one whole preserved reference face, of which there are at most $\beta+1-2(k-1)=o(n)$ at genus $k-1$. A part allows a change if modifying it alone reaches genus $k-1$ with the part marked. As in Lemma~\ref{lem:lowtail}, using \eqref{eq:marked} or the bound just stated, there are partitions with $b=o(n)$ and inputs of genus $k$ whose allowing parts have total size $o(n)$. Discard also the parts where the plane rotation still gives genus at least $k$; there $X_P\le b_P$, and since $\sum(M_P-X_P)\le M-k+b=o(n)$ their total maximum genus, hence by Lemma~\ref{lem:pairs} their total size, is $o(n)$. Call the rest \emph{good}.

In each good part, with the original exterior, choose a minimum-cost rotation reaching genus at least $k$ (the \emph{chosen} rotation). By Lemma~\ref{lem:sparse} the total cost is at most $M+2b$. Assembling all chosen rotations gives genus at least $k-3b$.

\emph{Local observation.} In any configuration of genus at least $k$ obtained by changing a good part, no two whole reference faces of that part meet at a vertex $v$ with all their corners away from $v$ preserved. Otherwise fix everything except $v$; prescribing the two reference transitions at $v$ and merging any three further faces through $v$ by three-corner changes that respect the prescriptions, we reach at most four faces through $v$ and genus at least $k-1$; then sort each vertex of the part back to its plane order by interchanges of blocks of prescribed adjacencies, which keep both faces. Each interchange changes the genus by at most one, and the endpoint has genus below $k$ by goodness, so some intermediate configuration is marked at genus exactly $k-1$, which is excluded.

\emph{Counting changed corners.} Among whole reference faces in good parts let $u$ and $s$ count those with zero and one changed corners in the chosen rotations. There are $\beta+1-o(n)$ such faces. From the assembled genus, $u\le d+1+6b+2(M-k)=d+o(n)$. By the local observation, distinct one-change faces have their changes at distinct vertices. With $N$ the number of changed vertices, $R$ their changed corners and $C_0$ their cost,
\[
s\le N\le C_0\le M+o(n),\qquad2(\beta+1-o(n))-2u-s\le R\le2C_0+N\le3M+o(n),
\]
a changed vertex having at least three changed corners. With $\beta=2M+d$ this forces $s,N,C_0=M+o(n)$, $R=3M+o(n)$ and $u=d+o(n)$: all but $o(n)$ changed vertices have exactly three changed corners, one of them on a one-change face, and all but $o(n)$ other changed corners lie on whole faces with exactly two changes (a face with $r\ge3$ changes has $r\le3(r-2)$).

\emph{The equality case.} Call a changed vertex \emph{ordinary} if it has exactly three changed corners and carries a one-change face; its rotation then differs from the reference by one three-block interchange. Restoring the reference order at an ordinary vertex lowers the cost by one, so by minimality it takes the genus from $k$ to $k-1$, splitting one face into three. If $d=o(n)$ this restores the one-change face and gives a marked output, so assume $u=\Omega(n)$.

No two zero-change faces meet, by the local observation. No one-change face meets a zero-change face in the same good part either: if the altered corner of the one-change face is at $v$, one block interchange at $v$ (treating each run of correct adjacencies as a block and moving the required next block into place) restores that reference adjacency and keeps every adjacency already correct, which gives both faces at genus at least $k-1$, and sorting as in the local observation gives the contradiction.

\emph{Choice of $U$ and $F$.} Call a face \emph{exceptional} if it crosses parts, touches a discarded part, has at least three changes, or is a whole two-change face that has a change either at a nonordinary vertex or at an ordinary vertex $p$ whose other two changed corners are not on a one-change face $S_p$ and a whole two-change face $F_p$ whose second change is at an ordinary vertex. By the counting above only $o(n)$ changed corners lie at nonordinary vertices or on whole faces with other than one or two changes; propagating these exceptions a bounded number of times, across the three corners of an ordinary vertex and across a two-change face, still involves $o(n)$ corners, so there are $o(n)$ exceptional faces. Discard also the $o(n)$ zero-change faces meeting a nonordinary changed vertex (none meets an ordinary vertex, by the local observation). Each of the remaining $\Omega(n)$ zero-change faces has at least three distinct neighbours across its edges (Section~\ref{sec:planar}), none of them zero-change or one-change. If for every such face all neighbours were exceptional, the simple bipartite subgraph of the plane dual between these $\Omega(n)$ faces and the $o(n)$ exceptional faces would have at least three edges per vertex on the first side, more than the bound $2|V|-4$ for simple bipartite plane graphs (Euler's formula with faces of length at least four). So there is a zero-change face $U$, with all its vertices unchanged, and a non-exceptional neighbour $F$: a whole two-change face with changes at ordinary vertices $p,q$, where at $p$ the other changes are on the one-change face $S_p$ and on a whole two-change face $F_p$ whose second change is at an ordinary vertex, and likewise $S_q,F_q$ at $q$.

Work in the chosen rotation of this part with the original exterior, and restore $p$ only. The restored corners of $F,F_p,S_p$ lie in three distinct actual faces, so $F_p\ne F$. The second change of $F_p$ is not at $q$: otherwise restoring $q$ as well would leave $F,F_p,S_q$ intact, and reapplying the change at $q$ would join $F$ and $F_p$, whereas restoring an ordinary vertex splits one face into three distinct faces through its corners. The same holds with $p$ and $q$ exchanged.

\emph{Constant labels.} With $p$ restored, label each edge of $U$ by the actual face across it; no label is $U$. Suppose two consecutive labels differ, at the common vertex $w$ of the two edges. The order at $w$ is the reference order, and the two corners there across from $U$ together with the corner of $U$ lie in three distinct faces, so the three-corner change at $w$ returns to genus $k$. Its two reference neighbours at $w$ are then $F$ and $F_p$. Indeed, the change at $w$ touches only the corners at $w$ of $U$ and of these two neighbours. If they were not $F$ and $F_p$, one of $F,F_p$, call it $G$, would keep all its corners at $w$. With $p$ restored, $G$ has a single change: at $q$ if $G=F$, and at the second ordinary vertex $z\ne q$ of $F_p$ if $G=F_p$. The one-change face $S_q$ or $S_z$ there is untouched: it is not $S_p$, since distinct one-change faces have their changes at distinct vertices, so restoring $p$ did not alter it, and it is neither $U$ nor a neighbour of $U$, so the change at $w$ did not alter it. Then $G$ and that face form the pair excluded by the local observation, in a configuration of genus $k$. But since $U$ has distinct neighbours across its edges and length at least three, the unordered pair $F,F_p$ is consecutive around $U$ at most once, while a nonconstant cyclic labelling has at least two changes. So all labels are equal, and likewise with $q$ restored instead.

\emph{Conclusion.} Restore both $p$ and $q$. Then $F,S_p,S_q$ are separate intact faces. Let $D_p,D_q$ be the actual faces through the corners of $F_p,F_q$ at $p$ and $q$; they are not among $F,S_p,S_q$, since these three trace their reference circuits. Moreover $D_p\ne D_q$: otherwise reapplying the change at $q$ would merge $F,S_q,D_q=D_p$, and the restored corners at $p$ could not lie in three distinct faces. Hence with only $p$ restored the actual face containing the darts of $F$ is the union of $F,S_q,D_q$, and with only $q$ restored it is the union of $F,S_p,D_p$; the two unions have exactly the darts of $F$ in common. One edge of $U$ is across from $F$, so by constant labels in both states every dart across an edge of $U$ lies in $F$. Then $U$ and $F$ share more than one edge, which is impossible.
\end{proof}

\subsection{Smoothing, comparison and curvature}
For real $t$ let $\Pr_t(\omega)\propto e^{tX(\omega)}$ on rotations. Using the disjoint short face pairs of Lemma~\ref{lem:pairs}, at each pair the reference pattern and the pattern with the three-corner change at the meeting vertex differ in genus by exactly one in every exterior. Conditional probabilities of the two-pattern events are bounded below, so as in Lemma~\ref{lem:bits}, for $|t|\le T$,
\begin{equation}\label{eq:planarbits}
X\ \text{under}\ \Pr_t\ \text{is a mixture of}\ a+\Bin(r,\tfrac12),\qquad\Pr(r<cn)\le e^{-cn},\ r\le n .
\end{equation}
At zero tilt, revealing vertex rotations one at a time and applying the bounded-differences inequality gives, for any union of induced pieces of total order $s$ with summed genus $Y$,
\begin{equation}\label{eq:planarsubg}
\E\exp(u(Y-\E Y))\le\exp(C_1su^2).
\end{equation}
Together these give $\Var X=\Theta(n)$, and Lemma~\ref{lem:pairs} at zero tilt gives $m,M-m=\Omega(n)$.

Let $t_i$ be the tilt with $\Pr_{t_i}(X\le i)=\frac12$. If $i,M-i\ge\epsilon n$ the tilts are bounded in terms of $\Delta,\epsilon$, since there are at most $((\Delta-1)!)^n$ rotations.

\begin{lemma}\label{lem:planarcomp}
Let $t=t_i$ be bounded, with $s=|t|\sqrt n\to\infty$, and put $p(j)=\Pr_t(X=j)$. Then $|\log(p(i+1)/p(i))|=o(|t|)$.
\end{lemma}

\begin{proof}
First, for each fixed $\rho>0$, $\Pr_t(|X-i|\le\rho|t|n)\ge\exp(-o(s^2))$. Take a partition \eqref{eq:sep} with $L=\lfloor\delta n\rfloor$ and $B=O_\delta(\sqrt n)$ cut edges, and combine parts into boundedly many groups of order at most $2\delta n$. Under the product law $Q$ tilted by $t\sum X_P$ the groups are independent and the density ratio with $\Pr_t$ is at most $e^{|t|B}=e^{O_\delta(s)}$ either way. By \eqref{eq:planarsubg}, exponential Markov and Cauchy--Schwarz against the exponential density, a group deviates from its untilted mean by more than $h=\rho|t|n/4$ with $Q$-probability at most $2\exp(-h^2/(C_2\delta n)+C_2\delta nt^2)$, which is $\exp(-\Omega(s^2))$ for small $\delta$. Take two independent tilted rotations on the two sides of the cut with all groups within bounds, and exchange whole groups one at a time; each step moves the first genus by at most $2h+B$, so some prefix lands in the band, and each prefix exchange costs a density factor $e^{4|t|B}$.

Next retain the components with $r\ge cn$ in \eqref{eq:planarbits}. For a binomial component with centre $z=a+r/2$ and masses $q(j)$, with $d_j=|j-z|$, standard estimates give $q(j)\le Cn^{-1/2}e^{-\gamma d_j^2/n}$, $|q(j+1)-q(j)|\le Cn^{-1}(1+d_j/\sqrt n)e^{-\gamma d_j^2/n}$, and $q(j)\ge C^{-1}n^{-1/2}e^{-Cd_j^2/n}$ for $d_j\le cn/4$. The weight of components with $|z-i|\le2\rho|t|n$ is at least $\exp(-o(s^2))$, so $p(i)\ge C^{-1}n^{-1/2}\exp(-4C\rho^2s^2-o(s^2))$. For components with $|z-i|\le\lambda|t|n$ the exact ratio gives $|q(i+1)-q(i)|\le C'(\lambda|t|+1/n)q(i)$, and all other contributions to $|p(i+1)-p(i)|$ total at most $e^{-cn}+C''n^{-1}e^{-\gamma\lambda^2s^2/2}$, which is $o(|t|p(i))$ once $\rho$ is small compared with $\lambda$ and $1/T$. Let $\lambda\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planar}(a)]
Since $g_{i+1}/g_i=e^{-t_i}\Pr_{t_i}(X=i+1)/\Pr_{t_i}(X=i)$, Lemma~\ref{lem:planarcomp} gives a rise for negative tilts and a fall for positive tilts in that regime. If $s$ stays bounded then $|i-m|=O(\sqrt n)$ by \eqref{eq:planarsubg} and the median condition; for $t\ge0$ the tilted law dominates the uniform one stochastically, so $i\ge m-O(\sqrt n)$, and symmetrically. For a sequence violating (a) at $|i-m|/\sqrt n\to\infty$, pass to a subsequence with $i/n,(M-i)/n$ converging: a zero limit is excluded by Lemma~\ref{lem:lowtail} or~\ref{lem:uptail}, and otherwise the tilts are bounded, $s\to\infty$, their signs are forced by the stochastic comparison, and Lemma~\ref{lem:planarcomp} rules out the violation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:planar}(b)--(d)]
(b) With a partition into pieces of size $o(n)$ and total cut $o(\sqrt n)$, put $Y=\sum X_P$; then $|X-Y|=o(\sqrt n)$, $\Var Y/\sigma^2\to1$ with $\sigma^2=\Var X\asymp n$, and by \eqref{eq:planarsubg} the absolute third moments total $O(\sum|P|^{3/2})=o(n^{3/2})$, so $(X-m)/\sigma\Rightarrow N(0,1)$. With the characteristic function bound $e^{-c_3n\theta^2}+e^{-c_3n}$ from \eqref{eq:planarbits} and Fourier inversion as in Lemma~\ref{lem:curv}, along any sequence with $(i-m)/\sigma\to x$,
\[
\sigma b_i\to\phi(x),\quad\sigma^2(b_{i+1}-b_i),\ \sigma^2(b_i-b_{i-1})\to\phi'(x),\quad\sigma^3(b_{i+1}-2b_i+b_{i-1})\to\phi''(x),
\]
with $b_i=g_i/\sum_jg_j$ and $\phi$ the standard normal density, so $\sigma^4(b_i^2-b_{i-1}b_{i+1})\to\phi'^2-\phi\phi''=\phi^2>0$. Hence strict log-concavity on every fixed window $|i-m|\le K\sigma$, and with part (a) outside a slightly smaller window, unimodality in the stated strict form.

(c) A tree decomposition of width $w$ has a balanced separator of at most $w+1$ vertices (delete a weighted centroid bag); recursing a fixed number of levels, grouping sides into at most three groups of at most two thirds of the parent, gives at most $3^l$ pieces at level $l$, each cut at a cost of $O_\Delta(w+1)$ edges, so $j$ levels cost $O_\Delta(3^j(w+1))$ cut edges in total and leave pieces of size at most $(2/3)^jn+1$. With $w=o(\sqrt n)$ let $j\to\infty$ slowly enough that $3^j(w+1)=o(\sqrt n)$. A $3$-connected planar graph is $2$-connected and $3$-edge-connected.

(d) Use the class graph $H_n$ for reference faces and call the endpoints of the $o(n)$ differing edges exceptional; erasing and inserting edges shows the minimum genus is $o(n)$, and $\beta$ changes by $o(n)$. In both tail arguments use \eqref{eq:sep} on $H_n$ and discard every part with an exceptional vertex (arranging $L$ times their number to be $o(n)$); Lemma~\ref{lem:pairs} still applies on the retained parts, giving \eqref{eq:planarbits}. In Lemma~\ref{lem:sparse} use the binary form of $G_n$, absorbing the reference form into the exterior; the internal and exterior cycle spaces of a retained part span a subspace of codimension at most $b_P$, so the rank bound $2(M_P+b_P)$ survives. In the upper tail count only whole reference faces in retained good parts, and use the assumed cuts of $G_n$ for the comparison. Adding the edges of a $K_5$ on each of $\lfloor\sqrt l\rfloor$ disjoint sets of five consecutive vertices of one cycle of the prism $C_l\times K_2$ gives bounded-degree examples of unbounded minimum genus that still have $O(l^{1/4})$-edge cuts into strips of about $l^{3/4}$ columns.
\end{proof}

\section{Computations}\label{sec:computations}

Only Proposition~\ref{prop:c100} depends on a computation; everything else is proved by hand, and the computations below are independent evidence. Polynomial coefficients and the unimodality and log-concavity comparisons use exact integers or rationals; the annealing scores and the logarithmic slopes are floating point.
\begin{itemize}
\item \emph{Certificate for Proposition~\ref{prop:c100}.} For at most $100$ branches the program enumerates the $2{,}343{,}926$ groups of variable multiplicities and checks $5{,}882{,}578$ coefficients of \eqref{eq:testcleared}, all nonnegative. A second program, sharing no code, uses bivariate generating functions that keep both orientations and agrees. The branch formula was compared with direct enumeration of edge subsets on $227$ small trees.
\item \emph{Trees and products.} $Z_T$ is log-concave for every tree with at most $16$ vertices, a recheck of Chen and Wang's range, which covers trees up to $17$ vertices since $G_T$ has $2(n-1)$ vertices. Among $T_{s,r}$ with $r<24$, $s<90$, $371$ are not log-concave and all are unimodal, as are the $6{,}105$ pairwise products, with repetition, of a seeded sample of $110$ of them. Exhaustive enumeration of $141{,}082$ rooted trees of order at most $15$ found no non-unimodal $Z_T$.
\item \emph{Product lemma.} $20{,}000$ random products of sequences passing the test, and exhaustive pairs and triples of small integer sequences ($17{,}391$ pairs, $19{,}600$ triples), are unimodal.
\item \emph{Planar graphs.} The facial-walk genus was computed at every rotation of $57$ graphs of the class on at most seven vertices ($54{,}338{,}960$ rotations). The local thresholds of Section~\ref{sec:planar} were checked at every rotation of $13$ graphs, the cube among them ($154{,}128$ rotations, $1{,}794{,}576$ thresholds), and $\operatorname{rank}B=2X$ at all $55{,}440$ rotations of $K_4$, the prism, the cube, the octahedron, $W_5$ and $W_6$, without failure.
\item \emph{Searches for a counterexample.} Annealing searches over forests of depth at most six ($646{,}546$ mutation proposals; each forest evaluated has its coefficients computed exactly and is scored in floating point) found no valley; these searches are heuristic, not exhaustive. All $1{,}100$ log-concavity failures of the $371$ trees above, and all $3{,}651$ failures in $2{,}000$ seeded pair products of them, lie before the mode, where the coefficient ratio just below the failure exceeds $e^{9}>8{,}000$.
\end{itemize}

\section{What remains}\label{sec:open}
For forests the open range is $\frac12<D<D_0$ with $U>1$ for every rooting, with $D_0$ not evaluated. Remark~\ref{rem:valley} says a counterexample would have its valley near the maximum genus. The parameter $h=1$ of Lemma~\ref{lem:d4} does not extend to deeper trees: for the tree whose root has $5$ children, each with $200$ children, each with one leaf, an exact computation shows that the test holds exactly for $h\ge h_0$ with $h_0\approx1.1362$ (the binding comparison is at $j=19$). We do not know whether every tree passes the test for some $h$; if so, Lemma~\ref{lem:product} would settle unimodality for all forests. In the computations every failure of log-concavity sits where consecutive coefficients grow by a large factor, as Theorem~\ref{thm:trees} proves for diameter four; a proof of such a statement for all forests would imply unimodality. For planar graphs, the cut hypothesis of Theorem~\ref{thm:planar}(b) is what is missing in general: without it the cut error in \eqref{eq:cut} can be of the order of the standard deviation.

\section*{Code and data}
\begin{sloppypar}
The certificate, the independent recheck and the exploratory programs are in the folder \texttt{genus-unimodality} of the repository \url{https://github.com/jvvk/mathematics}, at tag \texttt{genus-unimodality-v1}.
\end{sloppypar}

Prepared with AI assistance.

\end{document}